\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{The sharp exponent for coefficientwise powers of real-rooted quintics}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a polynomial $f=\sum a_jX^j$ with positive coefficients let $T_pf=\sum a_j^pX^j$. We determine all real $p$ for which $T_p$ maps every quintic with positive coefficients and only real zeros to a polynomial with only real zeros. These are $p=1$ and $p\ge p_4$, where $p_4=1.14772\ldots$ is the root above $1$ of $6^p+2=2\cdot4^p$. For $p\ge p_4$ the five zeros of $T_pf$ are distinct. Previously the property was known for $p\ge7/5$, and the optimal bound was open. The threshold is the same as for quartics, and the extremal quintics are $(1+X)^4(1+\varepsilon X)$ with $\varepsilon\to0$. The proof also covers degrees two to four. One step, the absence of common zeros of three cubics in a compact parameter region, is a computer check in outward-rounded interval arithmetic.
\end{abstract}

\section{Results}

For $f=\sum_ja_jX^j$ with all $a_j>0$ and real $p$ let $T_pf=\sum_ja_j^pX^j$. Let $C_n$ be the set of such $f$ of exact degree $n$ with only real, hence negative, zeros. Repeated zeros are allowed. The question for which $p$ the map $T_p$ preserves real-rootedness up to a prescribed degree is asked in \cite[Question 38.4]{khare}. In \cite{wz} it was shown that all sufficiently large $p$ work in each fixed degree. A sharp exponent for quartics is given in \cite{quartic}, and powers of binomial rows are treated in \cite{km}. For quintics it was shown in \cite{kim} that every $p\ge7/5$ works, with five distinct zeros, and that $p=8/7$ fails; the optimal bound was left open.

Let $g(p)=6^p+2-2\cdot4^p$ and let $p_4=1.1477203\ldots$ be its unique zero above $1$ (Lemma \ref{binom}).

\begin{theorem}\label{five}
For real $p$, the map $T_p$ sends every $f\in C_5$ to a polynomial with only real zeros if and only if $p=1$ or $p\ge p_4$. For $p\ge p_4$ the five zeros of $T_pf$ are distinct.
\end{theorem}

\begin{theorem}\label{four}
The same exponents are admissible for $C_4$. For $p>p_4$ the zeros of $T_pf$ are distinct. For $p=p_4$ they coincide in part for $f=(1+X)^4$.
\end{theorem}

\begin{theorem}\label{three}
For $n\in\{2,3\}$ the map $T_p$ preserves real-rootedness on $C_n$ if and only if $p\ge1$, and for $p>1$ the zeros of $T_pf$ are distinct.
\end{theorem}

Theorem \ref{four} is a further proof of the quartic threshold of \cite{quartic}; we include it because the proof for quintics uses it.

The idea is as follows. If the property fails for some exponent above $p_4$, there is a largest exponent $P$ at which it fails, and it is attained by a quintic $f$, because degenerating sequences reduce to lower degree. At $P$ one can move whole blocks of equal zeros of $f$ without losing real-rootedness of $T_Pf$. This gives a first-order condition which says that $a_j^{P-1}s^j$ is an exponential polynomial in $j$ with few terms. Newton's inequalities exclude this if $f$ has at least three distinct zeros. Two one-parameter families remain, and these are excluded by computer.

\section{Preliminaries}

We say that $f\in C_n$ is \emph{good at $p$} if $T_pf$ has $n$ distinct real zeros. For fixed $n$ this is an open condition on $(f,p)$. Put $N_j=a_{j-1}a_{j+1}/a_j^2$ for $1\le j\le n-1$. Newton's inequalities say
\[N_j\le\frac{j(n-j)}{(j+1)(n-j+1)}.\]
So $N_j\le1/2$ if $n\le5$; further $N_1,N_4\le2/5$ for $n=5$, and $N_1,N_3\le3/8$ for $n=4$. We have $T_p(f(cX))=(T_pf)(c^pX)$ for $c>0$, $T_p(cf)=c^pT_pf$, and $T_p$ commutes with $f\mapsto X^nf(1/X)$.

\begin{lemma}\label{binom}
\begin{enumerate}[label=(\alph*)]
\item $(1+X)^2$ and $(1+X)^3$ are good at every $p>1$.
\item $g$ has exactly one zero $p_4>1$, with $g<0$ on $(1,p_4)$ and $g>0$ on $(p_4,\infty)$, and $1.1477203<p_4<1.1477204$. The quartic $(1+X)^4$ is good at every $p>p_4$, and $T_p(1+X)^4$ has a non-real zero for $1<p<p_4$.
\item $(1+X)^5$ is good at every $p\ge1.14$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a reciprocal polynomial put $Y=-(X+1/X)$. A pair of distinct negative zeros $X,1/X$ corresponds to $Y>2$.

(a) We have $4^p>4$. The cubic is $(1+X)(1+(3^p-1)X+X^2)$ with $3^p-1>2$.

(b) The function $g(p)/4^p=(3/2)^p+2\cdot4^{-p}-2$ is strictly convex, vanishes at $p=1$ and has negative slope there. This gives the sign pattern; the enclosure is a numerical evaluation. Next, $T_p(1+X)^4=X^2h(Y)$ with $h(Y)=Y^2-4^pY+6^p-2$, so $h(2)=g(p)$, and the vertex is $4^p/2>2$ for $p>1$. The discriminant divided by $6^p$ is $(8/3)^p+8\cdot6^{-p}-4$. This is convex, zero at $p=1$ and has positive slope there, so it is positive for $p>1$. If $p>p_4$, then both zeros of $h$ are distinct and greater than $2$. If $1<p<p_4$, then $h(2)<0<h(0)$, so $h$ has a zero in $(0,2)$, which gives non-real $X$.

(c) We have $T_p(1+X)^5=(1+X)X^2h(Y)$ with $h(Y)=Y^2-(5^p-1)Y+10^p-5^p-1$, whose vertex is greater than $2$. Here $h(2)=5^p(2^p+5^{1-p}-3)$. The bracket is strictly convex, zero at $p=1$ and positive at $p=1.14$, so it is positive for $p\ge1.14$. The discriminant is $10^p\bigl((5/2)^p+2\cdot2^{-p}+5\cdot10^{-p}-4\bigr)$, and the bracket is convex, zero at $p=1$ and has positive slope there. So $h$ has two distinct zeros greater than $2$, and $X=-1$ is a fifth zero.
\end{proof}

\begin{lemma}\label{large}
If $n\le5$ and $p>2$, then every $f\in C_n$ is good at $p$.
\end{lemma}
\begin{proof}
We have $N_j^p<1/4$. Put $x_j=(a_{j-1}/a_{j+1})^{p/2}$ for $1\le j\le n-1$. These numbers increase strictly, since the quotients $a_{i-1}/a_i$ do. At $X=-x_j$ the terms of $T_pf$, divided by the $j$-th term, are $1$ at index $j$ and $-u$ at $j-1$ and $j+1$, with $u=N_j^{p/2}<1/2$. On each side the further terms alternate in sign, starting with a positive one, and decrease in absolute value by log-concavity and $u<1$. So the sum is at least $1-2u>0$, and $T_pf(-x_j)$ has the sign $(-1)^j$. Together with the signs at $0$ and near $-\infty$ this gives $n$ sign changes.
\end{proof}

\begin{lemma}\label{clusters}
Let $p_m\to P>0$ and $f_m\in C_n$. Suppose that the zeros of $f_m$ split into groups of sizes $d_1,d_2,\dots$ such that ratios of zeros inside a group stay bounded and ratios between consecutive groups tend to infinity. If every member of every $C_{d_i}$ is good at $P$, then for a subsequence $f_m$ is good at $p_m$ for all large $m$.
\end{lemma}
\begin{proof}
Let $c_i=c_i(m)$ be the modulus of a zero in group $i$. For a subsequence and after division by constants, $f_m(c_iX)\to X^{e_i}F_i(X)$ coefficientwise, where $F_i\in C_{d_i}$ and $e_i$ is the number of zeros in smaller groups. The map $(t,p)\mapsto t^p$ is continuous on $[0,\infty)\times(0,\infty)$, so $T_{p_m}(f_m(c_iX))\to X^{e_i}T_PF_i$. The polynomial $T_PF_i$ has $d_i$ distinct negative zeros. By Hurwitz's theorem $T_{p_m}(f_m(c_iX))$ has exactly one zero near each of them, and this zero is real because the coefficients are real. In the original variable these zeros have size $c_i^{p_m}$ up to bounded factors, and the ratios of these scales tend to infinity. So zeros from different groups are distinct, and we have found $\sum d_i=n$ real zeros.
\end{proof}

\section{The first-order condition}

\begin{lemma}\label{crit}
Let $p>0$, and let $f\in C_n$ be such that $T_pF$ is real-rooted for all $F\in C_n$ near $f$, while $T_pf$ has a multiple zero $-s$. Let $-r_1,\dots,-r_k$ be the distinct zeros of $f$, with multiplicities $m_1,\dots,m_k$. Then
\[b_j:=a_j^{p-1}s^j=\sum_{l=1}^kP_l(j)\,r_l^{\,j}\qquad(0\le j\le n)\]
with polynomials $P_l$ of degree at most $m_l-2$, where $P_l=0$ if $m_l=1$.
\end{lemma}
\begin{proof}
Put $W=\prod_l(X+r_l)^{m_l-1}$. Moving a zero $-r_l$ with its full multiplicity, and changing the leading coefficient, gives smooth curves $f_t$ in $C_n$, defined for $t$ in an interval around $0$, with $f_0=f$. Their derivatives $h$ at $t=0$ fill the span of $f$ and the $f/(X+r_l)$. By Lagrange interpolation this span is the set of products of $W$ with polynomials of degree at most $k$. Put $G_t=T_pf_t$ and $L(h)=\sum_j(-1)^jb_jh_j$. Then $\frac{d}{dt}G_t(-s)=pL(h)$ at $t=0$.

We claim $L(h)=0$. Suppose not. Let $M\ge2$ be the order of the zero $-s$ of $G_0$ and $A=G_0^{(M)}(-s)/M!$. Locally uniformly in $w$,
\[|t|^{-1}G_t(-s+|t|^{1/M}w)\ \to\ Aw^M+\operatorname{sign}(t)\,pL(h)\qquad(t\to0^+\text{ or }t\to0^-).\]
For $M=2$ one of the two signs gives a limit with non-real zeros, and for $M\ge3$ both do. By Hurwitz's theorem $G_t$ has non-real zeros for small $t$ of this sign, a contradiction.

So $L$ vanishes on all multiples of $W$ of degree at most $n$. The space of linear functionals with this property has dimension $\deg W=n-k$ and is spanned by the maps $h\mapsto\bigl((X\,d/dX)^ih\bigr)(-r_l)$ with $0\le i\le m_l-2$. Comparing coefficients gives the formula.
\end{proof}

\begin{lemma}\label{few}
In Lemma \ref{crit} let $p>1$ and $q=p-1$.
\begin{enumerate}[label=(\roman*)]
\item The cases $k=n$ and $k=n-1$ are impossible.
\item If $n\ge3$ and $k=n-2$, then $N_{n-1}^q>1-\frac1{(n-1)^2}$ or $N_1^q>1-\frac1{(n-1)^2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Note that $b_{j-1}b_{j+1}/b_j^2=N_j^q<1$. If $k=n$, then $b=0$, but $b_j>0$. If $k=n-1$, then $b_j=\alpha r^j$ and $N_j^q=1$. This proves (i).

For (ii) there are two cases. First let $b_j=\alpha r^j+\beta r'^j$ with $r>r'$. As in (i), $\alpha,\beta\ne0$. From $b_j^2-b_{j-1}b_{j+1}=-\alpha\beta(rr')^{j-1}(r-r')^2>0$ we get $\alpha\beta<0$. If $\alpha>0>\beta$, let $\lambda=r/r'>1$ and $\kappa=\alpha/|\beta|$. Then $b_0>0$ gives $\kappa>1$, and
\[1-N_j^q=\frac{\kappa\lambda^{j-1}(\lambda-1)^2}{(\kappa\lambda^j-1)^2}<\frac{\lambda^{j-1}(\lambda-1)^2}{(\lambda^j-1)^2}=\frac{\lambda^{j-1}}{(1+\lambda+\dots+\lambda^{j-1})^2}\le\frac1{j^2},\]
since the second expression decreases in $\kappa$, and by the inequality of arithmetic and geometric means. Take $j=n-1$. If $\alpha<0<\beta$, reverse the order of the coefficients, with $b_n>0$ in place of $b_0>0$, and get the statement for $N_1$. In the second case $b_j=(\alpha+\beta j)r^j$ with $\beta\ne0$, and $1-N_j^q=\beta^2/(\alpha+\beta j)^2$. If $\beta>0$, then $\alpha=b_0>0$ and this is less than $1/j^2$. If $\beta<0$, reverse the order.
\end{proof}

\section{Degrees two to four}

\begin{proposition}\label{low}
Every $f\in C_1\cup C_2\cup C_3$ is good at every $p>1$, and every $f\in C_4$ is good at every $p>p_4$.
\end{proposition}
\begin{proof}
The case $n=1$ is trivial. We use induction on $n=2,3,4$, with $p_0=1$ for $n\le3$ and $p_0=p_4$ for $n=4$. Suppose that some $f$ is not good at some exponent above $p_0$. Let $P$ be the supremum of all $p$ at which some member of $C_n$ is not good. Then $p_0<P\le2$ by Lemma \ref{large}. Take $f_m$ not good at $p_m\to P$.

If ratios of zeros of the $f_m$ are unbounded, then a subsequence has at least two groups as in Lemma \ref{clusters}, of sizes less than $n$. The corresponding classes are good at $P$ by induction, and Lemma \ref{clusters} contradicts the choice of $f_m$. So after scaling $f_m\to f\in C_n$ for a subsequence, and $f$ is not good at $P$, because being good is an open condition. For $p>P$ every member of $C_n$ is good at $p$. Letting $p\to P$ we see that $T_PF$ is real-rooted for every $F\in C_n$. So $T_Pf$ is real-rooted with a multiple zero, and Lemma \ref{crit} applies with $q=P-1>p_0-1$.

By Lemma \ref{few}(i) we have $k\le n-2$. For $n=2$ nothing is left. If $n=4$ and $k=2$, then $q>0.1477$ and $N_1^q,N_3^q\le(3/8)^{0.1477}<8/9$, against Lemma \ref{few}(ii). If $k=1$, then $f$ is a multiple of $(1+rX)^n$, which is good at $P$ by Lemma \ref{binom}, a contradiction.
\end{proof}

\section{Degree five}

\begin{lemma}\label{comp}
Let $q\in[0.1477,1]$ and $0<t<1$. For
\[\text{(A)}\ f=(1+X)^4(1+tX)\qquad\text{and}\qquad\text{(B)}\ f=(1+X)^3(1+tX)^2\]
and $p=1+q$, no $s>0$ satisfies the conclusion of Lemma \ref{crit}.
\end{lemma}
\begin{proof}
The conclusion says that $b_j$ is a polynomial in $j$ of degree at most $2$ in case (A), and $b_j=\alpha+\beta j+\gamma t^{-j}$ in case (B). With the shift $E$ these sequences are annihilated by $(E-1)^3$ and by $(E-1)^2(tE-1)$. So for $j=0,1,2$
\[k_3b_{j+3}-k_2b_{j+2}+k_1b_{j+1}-k_0b_j=0,\]
with $(k_0,k_1,k_2,k_3)=(1,3,3,1)$ in case (A) and $(1,2+t,1+2t,t)$ in case (B). Let $R_j=N_j^q$ and $z=b_3/b_2>0$. Then $b_0,\dots,b_5$ divided by $b_2$ are
\[R_1R_2^2z^{-2},\quad R_2z^{-1},\quad1,\quad z,\quad R_3z^2,\quad R_4R_3^2z^3,\]
and the three equations become
\begin{align*}
E_0:\quad&k_3z^3-k_2z^2+k_1R_2z-k_0R_1R_2^2=0,\\
E_1:\quad&k_3R_3z^3-k_2z^2+k_1z-k_0R_2=0,\\
E_2:\quad&k_3R_4R_3^2z^3-k_2R_3z^2+k_1z-k_0=0.
\end{align*}
Here $R_j$ is an explicit function of $(t,q)$, and $s$ is eliminated. The program \texttt{boxes.cpp} bisects the region of $(t,q,z)$ until on every box at least one of the left sides of $E_0,E_1,E_2$ has a fixed strict sign. It uses $z\in[0,4]$ and $w=1/z\in[0,1/4]$, in the second case for the equations multiplied by $w^3$. The numerators and denominators of the $N_j$ are polynomials in $t$ with nonnegative coefficients, so $N_j$ is enclosed by monotonicity and by $N_j\le1/2$. In case (B), $N_4=(1+6t+3t^2)/(2+3t)^2$ after cancelling $t^2$, so the enclosure extends to $t=0$. Every floating-point operation is widened outward by one unit in the last place, and logarithm and exponential are series with explicit tail bounds. The four runs exclude these numbers of boxes:
\begin{center}
\begin{tabular}{lrr}
region & $t$ & boxes\\\hline
(A), $z\le4$ & $[0,1]$ & 3,141,193\\
(A), $z\ge4$ & $[0,1]$ & 1\\
(B), $z\le4$ & $[0,1]$ & 2,406,769\\
(B), $z\ge4$ & $[0.001,1]$ & 12,079
\end{tabular}
\end{center}
There remains case (B) with $0<t\le0.001$ and $z\ge4$. Subtracting $E_1$ from $R_3E_0$ and dividing by $z$ gives
\[(1-R_3)(1+2t)z=(2+t)(1-R_2R_3)-R_2(1-R_1R_2R_3)/z<2+t.\]
Here $N_3\le(3+6t+t^2)\,t(2+3t)\le0.00603$, so $R_3\le0.00603^{0.1477}<0.471$ and $z<(2+t)/(1-R_3)<4$, a contradiction.
\end{proof}

\begin{proposition}\label{quint}
Every $f\in C_5$ is good at every $p\ge p_4$.
\end{proposition}
\begin{proof}
First let $p>p_4$. If the statement fails, let $P\in(p_4,2]$ be the supremum of the exponents at which it fails. As in the proof of Proposition \ref{low}, sequences with unbounded ratios of zeros are excluded by Lemma \ref{clusters}, now with Proposition \ref{low} for the groups, which have at most four members, and $P>p_4$. So there is $f\in C_5$ to which Lemma \ref{crit} applies at $P$, with $q=P-1\in(0.1477,1]$. Let $k$ be the number of distinct zeros of $f$.
\begin{itemize}
\item $k=5$ and $k=4$ are impossible by Lemma \ref{few}(i).
\item $k=3$: we have $N_1^q,N_4^q\le(2/5)^{0.1477}<15/16$, against Lemma \ref{few}(ii).
\item $k=2$: the multiplicities are $4,1$ or $3,2$. After scaling, $f$ is a multiple of $(1+X)^4(1+tX)$ or $(1+X)^3(1+tX)^2$ with $t\ne1$. Replacing $f$ by $X^5f(1/X)$ and scaling replaces $t$ by $1/t$ and keeps the hypotheses. So we may take $0<t<1$, and Lemma \ref{comp} gives a contradiction.
\item $k=1$: a multiple of $(1+rX)^5$ is good at $P$ by Lemma \ref{binom}(c).
\end{itemize}
Now let $p=p_4$. Letting $p\to p_4$ from above, we see that $T_{p_4}F$ is real-rooted for all $F\in C_5$. If $T_{p_4}f$ had a multiple zero, then Lemma \ref{crit} would apply with $q=p_4-1>0.1477$, and the same cases give a contradiction.
\end{proof}

\begin{proof}[Proof of Theorems \ref{five}, \ref{four} and \ref{three}]
Propositions \ref{low} and \ref{quint} give the sufficiency for $p>1$ and the distinct zeros; for $C_4$ and $p=p_4$ take limits from above, and note that $h(2)=g(p_4)=0$ in Lemma \ref{binom}(b), so $T_{p_4}(1+X)^4$ has a double zero at $-1$. For $p=1$ there is nothing to show. It remains to see that the other exponents fail.

Let $1<p<p_4$. Then $T_p(1+X)^4$ has a non-real zero, which settles $n=4$. As $\varepsilon\to0^+$, $T_p\bigl((1+X)^4(1+\varepsilon X)\bigr)\to T_p(1+X)^4$, so by Hurwitz's theorem a non-real zero persists for small $\varepsilon$. This settles $n=5$. Let $0<p<1$. Then $4^p<4$, so $T_p(1+X)^2$ has non-real zeros, and so has $T_p$ of $(1+X)^2(1+\varepsilon X)^{n-2}$ for small $\varepsilon>0$. For $p=0$ the polynomial $1+X+\dots+X^n$ has a non-real zero if $n\ge2$. For $p<0$ we have $N_j^p>1$, against Newton's inequalities for a real-rooted polynomial.
\end{proof}

\section{Scope}

The interval program and the script for the numerical constants are at \url{https://github.com/ssenge/LAIF/tree/main/laif/quintic-coefficient-powers}. The program assumes IEEE double arithmetic with rounding to nearest. Degrees six and higher are not covered.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}